\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[textwidth=6.32in,textheight=9.28in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\A}{\mathcal A}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{\Large\bfseries Random subsums have at most one exceptional bias\\[4pt]
\large Differential independence for arbitrary summable lengths}
\author{Jouni Helminen}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix any infinite summable sequence of positive real numbers.
Form a random subsum by retaining each term independently with
probability $p$. As $p$ varies strictly between zero and one,
excluding one half, all complex translates of the Laplace transforms
are jointly differentially independent. No spacing, arithmetic or
regularity assumption is imposed on the lengths. The proof uses
absolutely convergent Fourier series. We construct weights which
amplify a small part of the spectrum near zero while barely changing
any fixed frequency. A polynomial identity cannot survive this
operation. A counting argument controls coincident harmonics.
Independence persists over the field generated by meromorphic
solutions of polynomial equations in their own shifts and derivatives.
Over this same shift-differential field we establish two separate
extensions: first, independence persists over the differential field
generated by all uniform interval-sum transforms, so the fair law joins
the independent family unless the lengths are finitely many dyadic
tails up to finite changes; second, the biased family remains jointly
independent upon adjoining all complex translates and positive rational
dilates of primitive Dirichlet $L$-functions, including the Riemann
zeta function.
We further extend this arbitrary-length framework from two-point
Bernoulli laws to finite-support polynomial masks $P(e^{-x_n z})$
with cyclotomic (or empty) unit-circle part via a Bohr--Tur\'an $L^2$
non-vanishing lemma, establishing differential independence of all
translates over the shift-differential field whenever the cyclotomic
part does not telescope, whenever the lengths generate a finitely
generated group and $P$ has an off-circle root, or on arbitrary
summable lengths when the off-circle factor reduces to trivial
leading-shell rotational symmetry, together with multi-mask extensions
separately over uniform transforms and over primitive Dirichlet
$L$-functions, automatic dyadic-boundedness and $p$-adic divisibility
rigidity for all-roots-of-unity probability laws, and sharp
irrational-weight, gapped, and non-telescoping cyclotomic examples.
A final section documents the exact verification boundary of our
125-theorem Lean~4.36.0 core certificate.
\end{abstract}

\section{The theorem}
Let $x_n>0$ for $n\ge1$ and $\sum_n x_n<\infty$. Write
\[
 F_p(z)=\prod_{n\ge1}(1-p+p e^{-x_n z}),
 \qquad \E=\C(z,e^{\lambda z}:\lambda\in\C).
\]
The products are entire by local uniform convergence. They are the
Laplace transforms of $\sum_n x_n D_n$ for independent binary
variables with $\Pr(D_n=1)=p$.

\begin{theorem}\label{main}
For this one fixed sequence, the family
\[
 \left\{ F_p(z+b):\quad 0<p<1,\quad p\ne\tfrac12,\quad b\in\C\right\}
\]
indexed by distinct pairs $(p,b)$ is differentially independent
over $\E$. Equivalently, all its derivatives, including order zero,
are algebraically independent over $\E$.
\end{theorem}

For example, take the dyadic Bernoulli convolution $x_n=2^{-n}$ ($n\ge 1$).
At the unique fair bias $p=1/2$, the infinite product telescopes to the
Laplace transform of the uniform law on $[0,1]$,
\[
 F_{1/2}(z) \;=\; \prod_{n=1}^{\infty}\frac{1+e^{-2^{-n}z}}{2} \;=\; \frac{1-e^{-z}}{z},
\]
which is D-finite and differentially algebraic ($z F_{1/2}''+2F_{1/2}'+z F_{1/2}'+F_{1/2}=0$).
At every other interior bias $p\in(0,1)\setminus\{1/2\}$, $F_p$ satisfies
the Mahler-type functional equation $F_p(z)=(1-p+p e^{-z/2})F_p(z/2)$
(or $F_p(z)=(1-p+p e^{-z})F_p(z/2)$ when indexed from $n=0$), yet even the
translate list $F_p(z),F_p(z+1),F_p(z+2),\ldots$ satisfies no nonzero
polynomial differential relation.
The theorem requires no spacing, regularity, or arithmetic structure:
it handles arbitrarily sparse super-exponentially decaying sequences
(such as $x_n=2^{-2^n}$), sequences with unboundedly growing repetitions
and multiplicities ($m_x\to\infty$ subject only to $\sum_x m_x x<\infty$),
dense finitely generated subgroups (such as $x_n=(\sqrt{2}-1)^n\in\Z+\sqrt{2}\Z$),
and sequences whose harmonics contain every prime logarithm ($x_\ell=2^{-\ell}\log\ell$).
At the endpoints $p=0,1$ the transforms are elementary, and a finite
sequence gives exponential polynomials.

In fact the coefficients may include arbitrary periodic meromorphic
functions with unrelated periods, and the gamma function. Theorem~\ref{field}
gives a general principle explaining this strengthening.

For geometric lengths $x_n=q^n$, $q$-difference and dilation equations
provide classical tools for varying parameters (see, e.g.,
\cite{hardouin,peres} for difference Galois theory and Bernoulli
convolutions). Here the lengths need not obey any recurrence and may
all lie in a dense finitely generated group such as $\Z+\sqrt2\Z$.
Section~\ref{euler} shows that one can adjoin, for example,
$\zeta(z)$, $\zeta(2z)$ and all their translates. The lengths may
even be chosen so that every prime logarithm occurs as a harmonic.
Section~\ref{thermal} applies this to Fisher information and heat
capacity.

The main obstacle is that a frequency $t$ may receive contributions
from every length $t/k$. Section~4 uses a whole interval of
harmonics to avoid this cancellation. Section~5 shows how to
amplify a surviving coefficient without also amplifying frequencies
far from zero.

\section{An obstruction to polynomial identities}
Let $G$ be a countable additive subgroup of $\R$. Use the algebra
$\A=\ell^1(G)$ with convolution, writing its elements as
$\sum_{t\in G} f_t e^{-itu}$ on the real $u$-axis.
Coefficients are unique by averaging against $e^{itu}$.
For vectors use the sum of the component norms. A weight
$w:G\to[1,\infty)$ will be bounded, symmetric and submultiplicative,
with $w(0)=1$. Write $Wf$ for coefficientwise multiplication by $w$.

\begin{lemma}\label{amplify}
Suppose $Y\in\A^r$ and $P\in\C[X_1,\ldots,X_r]$ satisfy
$P(Y)=0$. Suppose the Fourier coefficients of the row
$B=\nabla P(Y)$ span $\C^r$. Then for every sufficiently small fixed $\varepsilon>0$ there is
no sequence of weights $w_n$ tending pointwise to one with
\[
 H_n=(W_n-I)Y,\qquad \norm{H_n}=\varepsilon,\qquad
 \sum_{t\notin E_n}|(H_n)_t|_1\longrightarrow0,
\]
where $E_n\subset G$ satisfy the following separation condition.
For each fixed finite set $A\subset G$, the translates
$E_n+s$ for $s\in A$ are eventually pairwise disjoint.
In particular one can take $E_n=G\cap[-\eta_n,\eta_n]$
with $\eta_n\downarrow0$.
\end{lemma}
\begin{proof}
First, for some $c>0$ independent of $\varepsilon$,
\begin{equation}\label{lower}
 \liminf_n\norm{BH_n}\ge c\varepsilon .
\end{equation}
Choose finitely many spanning coefficients $B_s$. For vectors $v$
the sum of $|B_s v|$ over these indices bounds $|v|_1$ below by a
positive multiple. Truncate $B$ to a finite set containing them
with omitted norm less than half that multiple. Write $B^0$ for this
truncation and $H_n^0$ for the restriction to $E_n$. By separation,
for all large $n$,
\[
 \norm{B^0 H_n^0}
 =\sum_{t\in E_n}\sum_{s\in\supp B^0}|B_s(H_n)_t|.
\]
The discarded part of $H_n$ tends to zero in norm and the error
from $B-B^0$ costs at most half the lower bound times
$\varepsilon$. This proves \eqref{lower}.

On the other hand
\begin{equation}\label{upper}
 \limsup_n\norm{W_n P(Y)-P(Y)-BH_n}\le C\varepsilon^2,
 \qquad 0<\varepsilon\le1,
\end{equation}
with $C$ depending only on $Y,P$. To see this, split $Y=A+R$
by retaining a finite set of Fourier coefficients in $A$ and
putting the complementary coefficients in $R$, with
$\norm R\le\tau\le1$. Thus the supports are disjoint.
Monomials involving only $A$ contribute $o(1)$ to the difference
$W_nP(Y)-P(Y)$. For a fixed finite sum $D$ we have
\[
 \norm{W_n(DR)-D W_n R}
 \le\sum_{s}|D_s|(w_n(s)-1)\norm{W_n R}=o(1)
\]
componentwise. Indeed $w_n(t+s)/w_n(t)$ lies between
$1/w_n(s)$ and $w_n(s)$, and $\norm{W_nR}\le\tau+\varepsilon$.
Thus the terms linear in $R$ contribute
$\nabla P(A)H_n+o(1)$. Terms with at least two tails cost
$O((\tau+\varepsilon)^2)$ by submultiplicativity and
$\norm{W_nA}\le\norm Y+1$ for large $n$. Replacing $\nabla P(A)$ by $B$
costs $O(\tau\varepsilon)$. Take the upper limit first and
then let $\tau\downarrow0$. This proves \eqref{upper}.
Since $P(Y)=0$, the two bounds contradict each other for
sufficiently small $\varepsilon$.
\end{proof}

\section{The Fourier series of a hypothetical relation}
Fix a finite list of pairs. We may delete any finite prefix of
lengths, because its factors are nonzero elements of $\E$ and
multiplication by them is invertible over this differential field.
For each bias put
\[
 \rho_p=\min\{p/(1-p),(1-p)/p\}=e^{-a_p},\qquad
 s_p=\begin{cases}1&p<1/2,\\-1&p>1/2.\end{cases}
\]
Factor each shifted digit separately as
\[
 \begin{cases}
 (1-p)(1+\rho_p e^{-x(z+b)}) & p<1/2,\\
 p e^{-x(z+b)}(1+\rho_p e^{x(z+b)}) & p>1/2.
 \end{cases}
\]
Take the logarithmic derivative before summing over digits.
The scalar factors disappear, and for $p>1/2$ the exponential
prefactors contribute the convergent constant $-\sum_n x_n$
over the retained indices. Remove enough terms that
$|\Re b|x<a_p/2$ for all remaining lengths and all pairs.
Group equal lengths with multiplicities $m_x$, so
$\sum_x m_x x<\infty$.

It suffices to show that the logarithmic derivatives of the tail
products and all their ordinary derivatives are algebraically
independent over $\C$. Indeed differential independence persists
over $\E$ by the differential transcendence degree tower law
since $\E/\C$ is differentially algebraic. The logarithmic
derivatives belong to the differential field of the products,
so the products then have full differential transcendence degree.

Restrict these logarithmic jets to $z=iu$ and omit constant terms.
The resulting functions lie in $\A$ for the group generated by
the lengths. Expanding the logarithmic derivative by a geometric
series, the contribution at frequency $s_p kx$ to the jet of
derivative order $j\ge0$ is
\[
 m_x x\,(-1)^k e^{-a_p k}
 s_p(-s_p kx)^j e^{-s_p b kx},\qquad k\ge1.
\]
Absolute convergence follows from the prefix deletion and
summability. Contributions at the same frequency are added.

Suppose a finite vector $Z$ of these jets has a polynomial
relation over $\C$. Choose a nonzero relation of least total degree.
Factor out the subspace of constant directions in which its
directional derivative vanishes formally. In linear coordinates
adapted to this subspace the polynomial ignores those coordinates,
giving $P(Y)=0$ with $Y=LZ$ for a full row rank constant matrix
$L$. No degree was lost since substitution by $L$ is injective.
The coefficients of $\nabla P(Y)$ span the whole row space
$\C^r$, where $r$ is the number of retained variables. Otherwise
some nonzero constant direction gives either a lower-degree
relation or a formal direction of invariance, both impossible.

In $Y$ the contribution for a fixed $p,x,k$ now reads
\begin{equation}\label{terms}
 m_x x\,(-1)^k e^{-a_p k} V_p(kx)
 \quad\text{at frequency }s_p kx ,
\end{equation}
where $V_p(t)$ is a vector of exponential polynomials, formed
from the columns of $L$ using the displayed jet formula.
For each bias with a nonzero column this vector is not identically
zero. Indeed distinct exponentials are independent over polynomials,
as one sees by applying powers of the operators
$d/dt+s_p b$ to kill all but one exponent. Discard inactive biases.
Put $a=\min_p a_p$ and choose a minimizing bias $p_*$. On its
side of the frequency axis it is the unique minimizer, since the
odds are strictly monotone there.

\section{Finding a frequency that survives collisions}
Fix a small number $\delta>0$. Choose it so that on
$[\delta,2\delta]$ one component of $V_{p_*}$ has modulus
bounded below by $c_\delta>0$. This is possible for every
sufficiently small $\delta$ by analyticity at zero.

\begin{lemma}\label{block}
Let $X$ tend to zero through actual lengths. Retain only lengths
$x\le X$ in \eqref{terms}, writing $Y^{\le X}$ for their sum.
For all sufficiently small $X$ there is an integer
$\delta/X\le k\le 2\delta/X$ with
\[
 |(Y^{\le X})_{s_{p_*} kX}|_1
 \ge \tfrac12 c_\delta X e^{-ak}.
\]
One may forbid the multiples of any one integer $d\ge2$,
even if $d$ depends on $X$.
\end{lemma}
\begin{proof}
Divide the coefficient by $X e^{-ak}$. The chosen term has
component of modulus at least $m_X c_\delta$. At the same length
other biases on this side are exponentially smaller relative to
$m_X$ uniformly in the interval. At a smaller length a collision
requires $kX=(k+l)x$ with $l\ge1$. Its normalized size is at most
$C_\delta m_x x e^{-al}/X$ after summing over biases.
For each $x<X$ and $l$ there is at most one $k$, since
$k=lx/(X-x)$. There are at least $\delta/(3X)$ allowed integers
for small $X$. Thus the mean total normalized error from smaller
lengths is bounded by
\[
 \frac{3C_\delta}{\delta}
 \sum_{x<X}m_x x\sum_{l\ge1}e^{-al}=o(1).
\]
Since $m_X\ge1$, some allowed index gives the claim.
\end{proof}

\section{Constructing the weights}
We construct weights with an adjustable cap $R$ satisfying
$0\le R\le R_X=3a\delta/X$. In both constructions the contribution
of lengths $x\le X$ to the weighted norm at $|t|>8\delta$ is
$o(1)$ uniformly in the cap. In fact $|V_p(kx)|_1$ is bounded by $C(1+kx)^J e^{Ckx}$ for fixed
$C,J$. For small $X$ this is at most $C' e^{ak/4}$.
Since $k>8\delta/X$ and $w\le e^{R_X}$, the weighted sum is bounded
by
\[
 C''\sum_{x\le X} m_x x\sum_{k>8\delta/X}e^{-3ak/8}=o(1).
\]
At the other end, we will have $\norm{(W-I)Y}\to\infty$ at the
maximum cap. The norm starts at zero and depends continuously on
$R$ by dominated convergence for fixed $X$. Thus it can be set
equal to any fixed $\varepsilon>0$.

\subsection*{When the lengths do not generate a finitely generated group}
Enumerate the distinct lengths and let $H$ be generated by an
increasing finite prefix. Let $X$ be the largest length outside
$H$. It exists and tends to zero. Use
\[
 w(t)=\begin{cases}1&t\in H,\\ e^R&t\notin H.\end{cases}
\]
This weight is submultiplicative and tends pointwise to one.
Every larger length and its harmonics belong to $H$.
In Lemma~\ref{block} forbid multiples of the order of $X+H$
if finite. The resulting frequency lies outside $H$, so at full
cap the norm is at least
$(e^{R_X}-1)c_\delta X e^{-2a\delta/X}/2$, which diverges.
All contributions to $(W-I)Y$ come from lengths at most $X$,
giving the required estimate away from zero.

\subsection*{When the lengths generate a finitely generated group}
Choose an integral basis of the group and let $h(t)$ be the sum of
the absolute values of the integer coordinates. Thus
$h(kt)=|k|h(t)$ for integers $k$, even though small real lengths
can have large height. We use
\[
 w(t)=\exp\big(\min\{s h(t),R\}\big).
\]
These are symmetric submultiplicative weights. We need slopes
$s\downarrow0$ avoiding the transition where amplification nearly
balances exponential decay.

\begin{lemma}\label{gap}
For any fixed $B>0$ there are arbitrarily small $s>0$ such that
for every sufficiently small length $x$, with the cutoff independent
of $s$,
\[
 |s h(x)-a|\ge Bx\log(1/x).
\]
\end{lemma}
\begin{proof}
Choose a cutoff so the right side is below $a/2$.
On the $\log s$ axis each excluded interval has length
$O_a(Bx\log(1/x))$. In $-T\le\log s\le -T/2$ only heights at most
$2ae^T$ matter. In rank $d$ there are $O(e^{dT})$ such group
elements. For $x<e^{-(d+1)T}$ their total excluded length is
$O_B(T e^{-T})$ by monotonicity of $x\log(1/x)$ near zero.
For the others divide the total by $T$. Each summand is bounded by
a constant times $(d+1)x$ and tends to zero for fixed $x$.
Summability gives $o(T)$ total excluded length, leaving admissible
slopes.
\end{proof}

Take $B\delta>4$ and slopes as in Lemma~\ref{gap}. Call a length
upper if $sh(x)>a$ and lower otherwise. Finitely many lengths above
the cutoff are lower with a fixed positive gap for small $s$.
The set of upper lengths is nonempty by unboundedness of the heights. Its
largest element $X$ tends to zero.

For lower lengths the contribution to the weighted norm on
$|t|\ge\delta$ is bounded uniformly in $s,R$, and their
contribution there to $(W-I)Y$ tends to zero. Here are details.
For sufficiently small lower $x$, the absolute weighted summand
in \eqref{terms} is bounded by
\[
 C m_x x\exp\big(-\tfrac12 Bx\log(1/x)\, k\big),
\]
since the polynomial and exponential growth in $kx$ is absorbed
by half the gap. Summing for $k\ge\delta/x$ gives at most
$C_B m_x x^{B\delta/2}/\log(1/x)$, summable by the choice of $B$.
For the finitely many other lengths use $sh(x)\to0$ and the
original exponential decay. The assertions follow by domination,
since $w(t)\to1$ for fixed $t$.

At full cap the frequency in Lemma~\ref{block} satisfies
\[
 \min\{s k h(X),R_X\}-ak
 \ge \min\{B\delta\log(1/X),a\delta/X\}.
\]
Thus the weighted coefficient from $x\le X$ tends to infinity
in norm. Contributions from $x>X$ are bounded by the lower-length
estimate. This proves divergence at full cap. The same lower-length
estimate together with the small-length bound at the start of this
section controls $(W-I)Y$ on $|t|>8\delta$ uniformly in $R$.

\begin{proof}[Conclusion of Theorem~\ref{main}]
For any sufficiently small fixed $\varepsilon>0$ let $\delta$
decrease to zero. At each step choose the prefix or slope far
enough that the excess norm at full cap exceeds $\varepsilon$
and the excess outside $[-8\delta,8\delta]$ is less than $\delta$
for every cap. Require the prefix size to tend to infinity or
the slope to tend to zero. Tune the cap to make the excess norm
exactly $\varepsilon$. Take $E_n=G\cap[-8\delta,8\delta]$ at this step.
These weights contradict Lemma~\ref{amplify}.
\end{proof}

\section{How large can the coefficient field be?}
Write $\tau_b f(z)=f(z+b)$. Let $\mathcal D$ consist of all
meromorphic functions on $\C$ for which the list $(\tau_{b_j}f)_j$
is differentially dependent over $\C(z)$ for some finite set of
distinct shift parameters $b_j$. The functions themselves may coincide.
In other words, one nonzero polynomial in finitely many translates
and their derivatives vanishes, with rational function coefficients.
A single translate is allowed. This includes all differentially
algebraic functions, all periodic meromorphic functions, and
$\Gamma$ by $\Gamma(z+1)=z\Gamma(z)$ \cite{gamma}.

This dimension count is related to the growth of transcendence
degrees in difference algebra \cite{levin}. We give an elementary
argument so that the passage to arbitrary complex shifts is explicit.

\begin{theorem}\label{field}
The class $\mathcal D$ is a translation-invariant differential
field. Any family whose distinct indexed translates are jointly
differentially independent over $\C(z)$ retains that independence
over $\mathcal D$. In particular Theorem~\ref{main} holds over
$\mathcal D$.
\end{theorem}
\begin{proof}
Take finitely many generators $g_i\in\mathcal D$. For each choose
a minimal dependent set of shifts. Take a finitely generated
additive subgroup $\Lambda$ containing these shifts and any
finitely many other shifts needed below. Enlarge it if necessary
so it has positive rank $d$. In an integral basis use the box
$B_N=\{0,\ldots,N-1\}^d$. We claim
\[
 \operatorname{dtrdeg}_{\C(z)}
 \C(z)\langle \tau_v g_i:v\in B_N,\ i\text{ any}\rangle
 =O(N^{d-1}).
\]
For each generator order its shifts lexicographically. The last
is differentially algebraic over its predecessors by minimality.
Translate that dependence so the last position is $v$. Except
within a fixed width of the boundary of the box, all predecessors
are in the box and earlier in the same order. Thus only boundary
positions can increase differential transcendence degree. The
argument also works for a singleton dependence.

Every element of the differential field generated by the $g_i$
over $\C(z)$ has its $B_N$ translates in this same field of
translated generators. Since $N^d$ exceeds the bound for large
$N$, those translates are dependent. Translation invariance is
immediate from the definition, proving the field assertion.

Now suppose a list of $r$ indexed translates of the independent
family has a differential dependence over $\mathcal D$. Use its
finitely many coefficients as the $g_i$, including the shifts of
the list in $\Lambda$. Translate the relation by each $v\in B_N$.
One can choose $M\gg N^d$ disjoint copies of the indexed list since
each chosen copy excludes at most $r^2$ positions by differences
of shifts. Over the field of translated coefficients each copy
has differential rank at most $r-1$. Over $\C(z)$ the rank of
their union is therefore at most
\[
 M(r-1)+O(N^{d-1})<Mr
\]
for large $N$, contradicting independence.
\end{proof}

The field is maximal for this assertion about \emph{all} families.
Any function outside it already has all its translates differentially
independent over $\C(z)$, and adjoining that function as a coefficient
destroys this example.

\section{Changing the length sequence}
The proof also gives an exact rank formula when the bias is held
fixed and the sequence varies. For a finite family of sequences let
$m(x)$ be the column of multiplicities of $x$ in those sequences.
Assume the nonzero columns lie on finitely many rational lines.
This includes all families of sets without repetitions. Multiplicities
on each line can be arbitrarily large.

\begin{corollary}\label{rank}
Fix $p\in(0,1)\setminus\{1/2\}$. For each sequence take the biased
transform and all its translates by shifts in a common finite set
$S$. The differential transcendence degree over $\mathcal D$ is
\[
 |S|\dim_\Q\bigcap_{\delta>0}
 \operatorname{span}_\Q\{m(x):0<x<\delta\}.
\]
Every differential relation is obtained by substitution from
multiplicative identities up to finite products.
\end{corollary}
\begin{proof}
The tail spans stabilize by finite dimension. The integer vectors
orthogonal to the stable span form a saturated lattice, so extend
a basis to an integral basis. Take the corresponding Laurent
monomials separately at each shift. The orthogonal rows give finite
products belonging to $\E$. On the remaining rows write the
projected columns, after finite deletion, as $m_x v(x)$ with
$m_x$ a positive integer and $v(x)$ from a finite set of integer
vectors. Retain only vectors occurring infinitely often. They span
the full remaining space.

In the minimal relation argument the vector $V_p$ in
\eqref{terms} now depends on $v(x)$ by linearity. At least one
pattern has nonzero vector function, by spanning and independence
of the exponential polynomials. Omit lengths of inactive patterns
from $Y$ and generate $G$ using only the remaining ones. The lower
bound on the vector norm on $[\delta,2\delta]$ can be chosen
uniformly over the finitely many active patterns, choosing a
component separately for each pattern. The collision bound uses
only this lower bound and a uniform upper bound. Both constructions
of weights now apply. The remaining Laurent monomials are
therefore differentially independent over $\C(z)$ for every finite
set of shifts. Apply Theorem~\ref{field} to the family of unshifted
monomials. Inverting the integral change
of variables gives the final assertion.
\end{proof}

\paragraph{A family indexed by infinite binary strings.}
Enumerate the nonempty finite binary words by distinct positive
integers $j(w)$. To each infinite binary string assign the lengths
$2^{-j(w)}$ of its successive prefixes. Two different strings share
only finitely many lengths. In any finite selection every coordinate
vector thus occurs infinitely often. For one fixed bias as above,
the continuum of transforms and all their complex translates are
jointly differentially independent. All lengths come from a single
dyadic sequence.

\section{Adjoining all uniform sums}
Let $\mathcal U$ be the differential field generated over
$\mathcal D$ by all functions
\[
 U_m(z+b)=\prod_{x>0}T(x(z+b))^{m(x)},\qquad
 T(w)=\frac{1-e^{-w}}{w},\quad T(0)=1,
\]
where $b\in\C$, $m$ is integer valued with countable support
and $\sum_x x|m(x)|<\infty$. These are quotients of transforms
of sums of independent uniform interval variables. They include
all fair binary products, since $(1+e^{-w})/2=T(2w)/T(w)$.

\begin{theorem}\label{mix}
Theorem~\ref{main} holds over $\mathcal U$. In particular the
family can be enlarged over $\mathcal D$ by all translates of the
fair product on the same lengths unless, up to finite changes, the
lengths are a finite multiset union of geometric tails of ratio
$1/2$. In that exceptional case the fair product belongs to $\E$.
\end{theorem}

We establish three self-contained phase-randomization lemmas before
proving Theorem~\ref{mix}. For a uniform factor $T(xw)=(1-e^{-xw})/(xw)$,
its logarithmic derivative is $T'(w)/T(w)=1/(e^w-1)-1/w$, where
$g(w):=1/(e^w-1)$ has the meromorphic partial-fraction derivatives
\begin{equation}\label{poles}
 g^{(j)}(w)=(-1)^j j!\sum_{k\in\Z}(w-2\pi\ii k)^{-j-1}
 \qquad(j\ge1),
\end{equation}
and the randomized phase jets for a uniform array $m$ with shift $b$ are
\begin{equation}\label{phasejet}
 Z_{m,b,j}(z)
 =(-1)^j j!\sum_{x\in\supp m}\sum_{k\in\Z}
  m(x)\left(z+b-\frac{2\pi\ii(k+\chi(x))}{x}\right)^{-j-1}
 \qquad(j\ge1),
\end{equation}
where $\chi$ is Haar random on the compact character group of the
discrete additive group $G$ generated by all lengths, with values in $\R/\Z$
and $e(\theta):=e^{2\pi\ii\theta}$.

\begin{lemma}[Phase-pole transfer]\label{transfer}
The sums \eqref{phasejet} are almost surely meromorphic on $\C$, with
locally finite poles and absolute normal convergence of their tails on
compacts. Every polynomial relation over $\C$ among the
$(F_i'/F_i)^{(j)}$, $j\ge1$, for uniform products $F_i\in\mathcal U$
holds almost surely among the corresponding $Z_{i,j}$.
\end{lemma}
\begin{proof}
The expected counting measure of each pole lattice is $x/(2\pi)$
times length on its vertical line. Thus a compact neighborhood
meets only finitely many lattices almost surely. Outside that
neighborhood the expected sum of the absolute bounds from
\eqref{poles} on a smaller compact is $O_j(x)$ per length and shift,
before multiplication by the weights, by integrating the inverse powers
at distance at least one. Summability proves the assertion by exhaustion.

Translate $z$ by $-\ii t$ for uniform $0\le t\le R$, working at
first in a common right half-plane. For a finite list of lengths
the phases $tx/(2\pi)$ converge jointly in law to $\chi(x)$ by
averaging Fourier monomials. The actual kernel has the additional
subtraction $(-1)^j j!/(z+b-\ii t)^{j+1}$, which tends to zero
in probability. For $xR\ge1$ the mean absolute size of the periodic
part is $O_j(x)$ by comparison with the circle average, and that
of the subtraction is $O_j(1/R)=O_j(x)$. For $xR<1$ the difference
is $O_j(x^{j+1})$ by analyticity of $g(w)-1/w$ on $|w|\le2$,
for large $R$ and fixed $z$. These estimates pass convergence in
distribution to the sums by truncation. Polynomial zero sets are
closed. A countable dense set of $z$ and meromorphic continuation
complete the proof.
\end{proof}

\begin{lemma}[M\"obius prime-sieve phase detection]\label{detect}
Let $H\subset G$ be a finitely generated subgroup, and let $Y$ be a
finite linear combination of phase jets \eqref{phasejet} with
$\sum_{x,b}x|c_{x,b,j}|<\infty$. Suppose $Y$ is unchanged almost surely
as a meromorphic function by every character translation
$\chi\mapsto\chi+\eta$ with $\eta|_H=0$ (the null set may depend on
$\eta$). Then the active lengths of $Y$ outside $H$ are finite.
\end{lemma}
\begin{proof}
Separate the kernels by (1) derivative order $j$ (pole order $j+1$ in
\eqref{poles}), (2) rational lines $x/y\in\Q$ (lengths on distinct lines
have pairwise independent uniform phases, so their poles do not meet
almost surely, also after translating either by any fixed $\eta$), and
(3) on a line with representative $a$, shifts modulo $(2\pi\ii/a)\Q$.
For each positive $t\in G\setminus H$, construct a character $\eta$
killing $H$, nonzero on $t$, and taking rational (torsion) values on
$G$ by assigning $t$ a compatible nonzero rational phase and extending
one generator at a time with compatible rational roots; for such $\eta$,
commensurable lengths shift poles by rational multiples of $2\pi\ii/a$,
so the third separation is valid.

Equality of the meromorphic sums under translation implies equality of
principal parts in every separated group. Projecting the finitely many
complex coefficients defining $Y$ onto a $\Q$-basis and clearing a
common denominator yields integer coefficients $c_{x,b}$ in each group
with $\sum_{x,b}x|c_{x,b}|<\infty$. Equality of principal parts gives
equality of the projected sums by absolute convergence of the pure pole
series \eqref{poles}, with no entire remainder. Taking the Fourier
coefficient at $t\in G\setminus H$ in the right half-plane multiplies
by $e(\eta(t))\ne1$; expanding $g(w)=\sum_{h\ge1}e^{-hw}$ and
cancelling $(-t)^j e^{-tz}$ (justified termwise by the $L^1$ bound in
Lemma~\ref{transfer}) gives
\begin{equation}\label{harmonic}
 \sum_{x:\,t/x\in\N} x\sum_b c_{x,b} e^{-bt}=0
 \qquad(t>0,\ t\in G\setminus H).
\end{equation}
For all but finitely many rational lines every shift class is a
singleton. Cancelling the single exponential and applying \eqref{harmonic}
at $t/d$ with M\"obius weights $\mu(d)$ over squarefree divisors $d$ of
a finite product of primes $P$ leaves multiplier $1$ if $k=t/x$ avoids
all primes dividing $P$ and $0$ otherwise; exhausting the primes gives
$t c_t=0$ by dominated convergence, proving exact vanishing outside $H$
on all such lines. On any remaining line and shift class write
$b=b_0+\lambda r_b$ with $\lambda=2\pi\ii/a$ and distinct $r_b\in\Q$.
If infinitely many nonzero coefficient vectors occurred outside $H$, by
the Vandermonde determinant some moment $M_j(x)=\sum_b c_{x,b}r_b^j$
would be nonzero infinitely often; taking the least such $j$, for small
$t\notin H$ cancelling $e^{-b_0t}$ and dividing by $(-\lambda t)^j/j!$
gives $0=\sum_{x=t/k}x\bigl(M_j(x)+\sum_{\ell\ge1}C_\ell t^\ell M_{j+\ell}(x)\bigr)$
with $C_\ell=(-\lambda)^\ell j!/(j+\ell)!$. Sieving at $t/d$ with
$\mu(d)$ gives multiplier $\prod_{p\mid\gcd(k,P)}(1-p^{-\ell})\in[0,1]$
on each $\ell\ge1$ term, bounding all higher terms uniformly in $P$ by
$Ct\sum_{x\le t,b}x|c_{x,b}|$. Exhausting the primes yields
$|M_j(t)|\le C\sum_{x\le t,b}x|c_{x,b}|=o(1)$, contradicting the common
integer denominator of $M_j(t)$. Only finitely many lines, shift classes,
orders, and projections occur, proving the lemma.
\end{proof}

\begin{lemma}[Circle fractional-moment translation bound]\label{band}
Let $x_1,\ldots,x_m>0$ be frequencies and let $R(\chi)$ be a nonzero
rational expression in $e(\chi(x_k))$ whose numerator and denominator
have degree at most $D$ in each variable and do not vanish identically
on the character group. For fixed real $t$ and $\delta>0$,
\[
 \Pr\left\{\left|\frac{R(\chi+t\,\cdot/(2\pi))}{R(\chi)}-1\right|>\delta\right\}\longrightarrow0
 \qquad\text{as }D\sum_k x_k\longrightarrow0,
\]
uniformly in the coefficients and $m$.
\end{lemma}
\begin{proof}
First consider a nonzero one-variable polynomial $P$ of degree $d$ with
roots $a$ (with multiplicity) and $u$ uniform on the unit circle.
For $0<\rho<1$, $\mathbf E\bigl|\sum_a u/(u-a)\bigr|^\rho\le C_\rho d^\rho$:
splitting $|a|\le1$ (using $1/(1-a\bar u)$) and $|a|>1$ (using
$1-1/(1-u/a)$) writes each group as boundary values of an analytic
function $f$ of positive real part with $f(0)$ equal to the number of
terms, and $|f|^\rho\cos(\pi\rho/2)\le\Re(f^\rho)$ with the mean value
property and Fatou's lemma gives the bound. Excluding $|u-a|\le4|h|$ at
probability cost $O(d|h|)$, on the complement the logarithm of
$P(ue^{\ii h})/P(u)$ is $(e^{\ii h}-1)\sum_a u/(u-a)+O(h^2\sum_a|u-a|^{-2})$,
which tends to zero in probability uniformly as $d|h|\to0$ (and likewise
for a quotient). For general $x_1,\ldots,x_m$, choose an integral basis
$\alpha$ of the finitely generated subgroup they span, write
$x_k=m_k\cdot\alpha$, and pick integer vectors $n_L$ with $n_L/L\to\alpha$.
Along the circle in direction $n_L$, each variable becomes a phase times
$u^{m_k\cdot n_L}$ of total degree at most $D\sum_k m_k\cdot n_L$;
independently randomizing the torus basepoint and circle parameter
preserves Haar measure, and applying the circle estimate with $h=t/L$ as
$L\to\infty$ gives $|t|D\sum_k x_k\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mix}]
For finitely many unshifted uniform products select a maximal subset of
multiplicity functions independent over $\Q$ modulo finite support. All
the others, also after shifting, are algebraic over the corresponding
selected functions and $\E$ by clearing denominators. It suffices to
prove joint differential independence of the selected and biased
functions with all their translates over $\C(z)$, then apply
Theorem~\ref{field}. Any proposed relation over $\mathcal U$ uses only
finitely many generators.

Fix a finite list of distinct indexed translates. Take jets $(F'/F)^{(j)}$,
$j\ge1$, for all functions in the list. Independence of these jets
over constants suffices by the differential transcendence degree tower
law~\cite{kolchin}. Delete finitely many biased
factors before taking jets so their vertical pole lines miss the
closed strip $|\Re z|\le 2+\max |b|$, with the maximum taken over
all shifts. This is possible since the lines have real coordinates
$\log(p/(1-p))/x-\Re b$.

\paragraph{Passage to phases.}
On the compact character group of the discrete group generated by
all lengths, let $\chi$ be Haar random with values in $\R/\Z$.
For the uniform jets the vertical-translation limit of
Lemma~\ref{transfer} is the sum of pure pole series \eqref{phasejet}.
For the biased jets replace $e^{-xz}$ by
$e^{-xz+2\pi i\chi(x)}$ in the differentiated kernels. These biased sums
converge uniformly in phase on compact subsets of the strip by the
geometric expansion, after further finite deletion if needed.
They are almost surely meromorphic on the plane by the same
argument outside finitely many factors on each compact.
Work first in $1+\max |b|<\Re z<2+\max |b|$.
The two limits hold jointly since finite prefixes use the same
phase averaging. For the uniform interval products use truncation
in probability as in Lemma~\ref{transfer}, and for the biased terms
use the uniform bound just proved.
Thus any polynomial identity passes to an almost sure meromorphic
identity by the truncation proof of Lemma~\ref{transfer}.

Choose a least-degree phase relation and remove invariant directions
as in Section~3. Its resulting vector $Y$ must contain an active
uniform row. Otherwise continuity in the biased phases on the strip
permits setting $\chi=0$, contradicting Theorem~\ref{main} (adjoining
each function back to its differentiated logarithmic derivative
is differentially algebraic). Every nonzero combination of uniform
coordinates at a fixed order and shift has infinite support by
the choice of the subset. Indeed every tail has a nonzero rational
minor of full row size, which retains its rank over $\C$. Write $S$ for lengths active in the
uniform part of the rows.

\paragraph{If $S$ generates a finitely generated group.}
Each rational line meets $S$ finitely. Use distinct occupied lines,
excluding the finitely many where two shifts differ by a nonzero
rational multiple of $2\pi i/a$ for a representative length $a$.
On each line the largest active uniform length has an isolated
pole as a function of the circle phase at $z_0=-\Re b$ for an
active shift $b$: in a vertical translation parameter the pole one period
from $\Im b$ requires a positive integral multiple of that largest
length to coincide for the same shift. Pass to a fixed $b$.
The uniform line contribution tends to zero in probability by
summability, yet has unbounded norm at this pole. Condition on
open arcs where it approaches a unit vector, passing to a convergent
subsequence of vectors. The biased terms on the chosen line tend
to zero uniformly, even if infinitely many of them lie there.
Every off-line phase stays uniform under conditioning and each
fixed nonconstant Fourier monomial has mean zero eventually,
by rational independence from the chosen line. Thus the remaining
sum recovers its original law by truncation. The polynomial now
vanishes after translation of $Y(z_0)$ by the limiting unit vector.
Stationarity extends the identity to all $z$. Subtraction and least
degree force formal invariance under this translation, hence along
its direction, a contradiction.

\paragraph{Otherwise.}
Generate $H_n$ by increasing finite prefixes of all the lengths.
Some character translation killing $H_n$ changes $Y$ with positive
probability as a meromorphic function. Indeed if every such
translation preserves $Y$, comparison of principal parts in the
strip preserves the uniform part alone. All its poles lie there
and the absolute pure pole expansion has no remaining entire term.
Let $G_U$ be generated by $S$. Every character on $G_U$ killing
$G_U\cap H_n$ extends by zero on $H_n$ and then to the full group
by adjoining one generator at a time and taking compatible roots.
The intersection is finitely generated as a subgroup of $H_n$.
By Lemma~\ref{detect} applied with that intersection,
only finitely many lengths of $S$
could then lie outside $H_n$, a contradiction.

Let $\Delta_n$ denote the difference of $Y$ under such a character
translation killing $H_n$. At a fixed regular point in the strip
$\Delta_n$ tends to zero in probability and is nonzero almost surely,
by ergodicity of vertical translation $z\mapsto z-\ii t$ and isolated
zeros. Pass to a subsequence fixing the set of nonzero components.
For every such component the ratio of its vertically translated value
to its original value tends to one in probability for each fixed
translation. Indeed the finite truncations are rational in the phases
with degree per variable bounded solely by the list of jets and shifts.
The prefix cancels before clearing denominators. Thus the cost in
Lemma~\ref{band} is bounded by a constant times the sum of the
remaining distinct lengths, tending to zero. At each fixed $n$ the
ratios pass to the limit by almost sure nonvanishing, omitting
components identically zero.

Consequently any subsequential limiting law of
$\Delta_n/\|\Delta_n\|$ is jointly independent of the original
phases in the limit. Against a fixed nonconstant character,
vertical translation multiplies the character by a freely chosen
unit phase while changing any continuous function of the direction
by $o(1)$ in mean. Fourier approximation gives the product law.
Subtract the two identities and divide by $\|\Delta_n\|$.
Higher-order terms tend to zero in probability since $Y$ is tight
and $\Delta_n$ tends to zero in probability. Fubini under the
product law gives a fixed unit direction annihilating the gradient
almost surely. Stationarity extends this to a meromorphic identity,
contradicting minimality as before.

Finally the fair product has multiplicities $m(x)=a(x/2)-a(x)$
where $a$ counts the input lengths. This is finitely supported
exactly in the stated geometric case by following each doubling
orbit from its large end. Otherwise this single uniform array
is independent modulo finite support, as required.
\end{proof}

\paragraph{Why a fixed law matters.}
For $x_n=2^{-n}$, choose different binary probabilities by
$p_n/(1-p_n)=e^{-b x_n}$ with real $b\ne0$. All are biased, but
the product telescopes to $T(z+b)/T(b)$ with $T(z)=(1-e^{-z})/z$.
It is D-finite. The arguments above do not classify arbitrary
varying masks or infinite families of multiplicity directions.

\section{Random subsums and Euler products}\label{euler}
We can put two very different spectra in the same polynomial
identity. One has frequencies arbitrarily close to zero. The
other consists of harmonics of prime logarithms. No separation
between these two sets is assumed.

\begin{theorem}\label{dirichlet}
For the sequence in Theorem~\ref{main}, the following two lists
together are differentially independent over $\mathcal D$:
\begin{align*}
 &F_p(z+b) && (0<p<1,\ p\ne 1/2,\ b\in\C),\\
 &L(rz+b,\chi) && (r\in\Q_{>0},\ b\in\C,\ \chi\text{ primitive}).
\end{align*}
Use distinct indices in each list. The conductor-one character
gives $\zeta(rz+b)$.
\end{theorem}

For instance, the theorem permits one length $2^{-\ell}\log\ell$
for every prime $\ell$. The harmonics of each such length include
all multiples of $\log\ell$. The proof below still separates the
two families. Earlier work on independence for Dirichlet series
includes \cite{ostrowski,chiang,pong,nagoshi}. Our focus is the
mixed assertion, in which one spectrum accumulates at zero.

\paragraph{Two separated parts of the spectrum.}
The sets in Lemma~\ref{amplify} can simultaneously approach zero
and escape to infinity. For fixed positive integer $D$ we may use
\begin{equation}\label{escape}
 E_n=[-\eta_n,\eta_n]\ \cup\
 \{k\log\ell/D:k\ge1,\ \ell\text{ prime},\ \ell>P_n\},
 \quad \eta_n\downarrow0,\quad P_n\to\infty ,
\end{equation}
intersected with $G$. The two portions separate by size.
For distinct $s,s'$ a collision of translated prime frequencies
would give $\exp(D(s-s'))=\ell^k/(\ell')^{k'}$ up to inversion.
For a fixed ratio other than one, unique factorization allows only
finitely many participating primes, including when $\ell=\ell'$.

\begin{proof}[Proof of Theorem~\ref{dirichlet}]
Apply Theorem~\ref{field} to the unshifted family $F_p(z)$,
$L(rz,\chi)$. Its indexed translates give exactly the two lists
since $r\ne0$. Thus it suffices to work over $\C(z)$. Fix a finite
selection, take $D$ clearing the denominators of the slopes and
write $r=d/D$. Work on $z=\sigma+iu$ so far right that
$\Re(r\sigma+b)>1$ throughout the selection of $L$-functions.
Delete finite biased prefixes as in Section~3 with $b$ replaced
by $b+\sigma$. Use logarithmic derivatives and their derivatives,
as before. By the absolutely convergent Euler expansion
\cite{dir}, the contribution of a prime $\ell$ and $k\ge1$ to
the $j$th derivative of the logarithmic derivative of $L(rz+b,\chi)$
at frequency $kr\log\ell$ is
\[
 -r\log\ell\,(-kr\log\ell)^j\chi(\ell)^k
 \ell^{-k(r\sigma+b)} .
\]
In particular only prime powers occur. Let $G$ be generated by
the retained lengths and all $\log\ell/D$.

Suppose a relation exists and form $P,Y$ by the minimal relation
argument of Section~3. At least one arithmetic column must survive
the linear projection, or Theorem~\ref{main} already contradicts
the relation. Write $Y=Y_B+Y_L$ for the two contributions, which
may have overlapping Fourier support.

\emph{Survival at arbitrarily late primes.}
We show that the arithmetic part has a nonzero coefficient at
some harmonic of each prime in an infinite set. Choose the
smallest active numerator $d$ and let $M$ be divisible by all
slope numerators and all character orders in the list. Use
$k=1+Mh$, $h\ge0$. No larger active numerator $d'$ divides $kd$,
since $\gcd(k,d')=1$. No other prime contributes at that frequency.

Let $Q$ be a common multiple of the conductors. For primes
$\ell\equiv u\bmod Q$ in a unit class, the character factors
are $\chi(u)$. At the selected slope let $v_{b,\chi,j}$ be the
projection column for the indicated jet, using zero for missing
indices. For some $u,b,j$ we have
$\sum_\chi\chi(u)v_{b,\chi,j}\ne0$, by independence of distinct
characters on the units modulo $Q$. Distinct primitive characters
remain distinct there by uniqueness of the primitive inducing
character. Fix such a class. Dirichlet's theorem gives infinitely
many primes in it \cite{dir}.

After removing common nonzero factors, the vector coefficient as
a function of $h$ is an exponential polynomial with bases
$\ell^{-Mb}$ and at least one nonzero polynomial coefficient.
For distinct $b,b'$ those bases coincide for at most one prime,
since two such coincidences would give a rational ratio of two
prime logarithms. Discard the finitely many exceptions. Some
$h$ then gives a nonzero vector. Indeed for distinct nonzero
bases the sequences $h^j\alpha^h$ are linearly independent, by
applying powers of the forward shift minus the other bases.

\emph{Amplification.}
Write $K_n$ for the subgroup generated by the first $n$
retained lengths and the first $n$ prime logarithms divided by $D$.
Use weight one on $K_n$ and $e^R$ outside. The arithmetic excess
is supported on the second portion of \eqref{escape}, with $P_n$
the $n$th prime. It is nonzero for every $R>0$ since a finite-rank
group meets only finitely many prime lines nontrivially, by rational
independence of prime logarithms.

If $Y_B=0$ or there exists $n_0$ such that every retained
length belongs to $K_{n_0}$, the biased excess vanishes for
$n\ge n_0$ (take $n_0=1$ when $Y_B=0$). Tune $R$ directly
to the desired excess norm using the arithmetic part. Otherwise take the largest
length $X$ outside $K_n$ and use the non-finitely generated
construction of Section~5, with these enlarged subgroups.
The proof there uses only that the subgroups exhaust the lengths
and omit $X$. In particular $X\to0$. For fixed small $\delta$,
the selected harmonic in $[\delta,2\delta]$ in absolute value
misses the arithmetic excess for all large $n$. Thus the full
cap still gives diverging excess norm. For every cap up to it
the biased excess outside $[-8\delta,8\delta]$ is $o(1)$.

Tune the total excess norm to $\varepsilon$ and diagonalize as
in Section~5. The excess is supported up to $o(1)$ on sets of
the form \eqref{escape}. Lemma~\ref{amplify} gives a
contradiction. This proves the theorem.
\end{proof}

Primitivity removes repetitions up to finite Euler factors.
The restriction to positive slopes avoids the reflection formula.
The assertion is over $\mathcal D$. We have not adjoined the
full field $\mathcal U$ of Section~8 here. For the $L$-functions we work in the
half-plane of absolute convergence. No information on zero locations
is needed.

\section{A rank formula for fluctuation measurements}\label{thermal}
The mixed theorem has a direct interpretation in terms of exponential
families. Start with finitely many independent types of energy $E_j$,
one for each selected parameter, as follows.
\begin{itemize}
\item For each distinct biased probability use the subsum on our fixed
sequence, with transform $Z_j(z)=F_p(z)$.
\item For each distinct positive rational $r$ take $E_j=r\log N$,
where $\Pr(N=n)=n^{-s}/\zeta(s)$ for fixed $s>1$. Its transform
is $Z_j(z)=\zeta(s+rz)/\zeta(s)$.
\end{itemize}
At inverse temperature $t$ tilt the reference law by the density
$e^{-tE_j}/Z_j(t)$. Differentiation gives
\[
 I_j(t)=(\log Z_j)''(t)=\operatorname{Var}_t(E_j).
\]
The score is $-E_j+\mathbf E_t E_j$, so this is the Fisher information
in $t$. With Boltzmann constant one the heat capacity is $t^2 I_j(t)$,
by differentiating the mean energy with respect to $1/t$.
These equalities hold for $t>0$ and the response functions extend
meromorphically. All translates of the $I_j$ are jointly
differentially independent over $\mathcal D$. Indeed the corresponding
$Z_j$ satisfy Theorem~\ref{dirichlet}, and each translated $Z_j$
can be adjoined back by the differential equation
$ZZ''-(Z')^2=IZ^2$.

Let $\Lambda\subset\R$ have integral basis $h_1,\ldots,h_d$,
$d\ge1$, and write $v\cdot h=\sum v_i h_i$. For finitely many
measurements put
\[
 R_i(t)=\sum_{j,v} m_{ijv} I_j(t+v\cdot h),\qquad
 M_{ij}(X)=\sum_{v\in\Z^d}m_{ijv} X^v .
\]
The counts are nonnegative integers of finite support. This is the
Fisher information for independent copies with fixed offsets of the
tilt parameter, since scores add and have mean zero. Work at $t$
large enough for the finite collection in question.

\begin{corollary}
With $\rho$ the rank of $M$ over $\Q(X_1,\ldots,X_d)$ and
$B_N=\{0,\ldots,N-1\}^d$,
\[
 \operatorname{dtrdeg}_{\mathcal D}
 \mathcal D\langle R_i(z+v\cdot h):i,\ v\in B_N\rangle
 =\rho N^d+O(N^{d-1}).
\]
For any finite window, all polynomial differential relations
follow from constant linear relations by substitution and
differentiation.
\end{corollary}
\begin{proof}
The finite rank equals the rational vector-space dimension of the
rows $X^v M_i$ in the window, since the translated $I_j$ are free
and constant row reduction commutes with differentiation. Choose
$\rho$ rows independent over the rational function field. Their
$N^d$ translates per row are independent over $\Q$. For the upper
bound multiply every row by one common nonzero Laurent polynomial
clearing all denominators in its expression through the chosen
rows. This preserves linear rank and enlarges the box of required
translates by only a fixed width. The dimension is at most
$\rho(N+O(1))^d$.
\end{proof}

For example $R_1=I_1+I_2$ and $R_2=I_1+\tau_h I_2$ have rank
two per shift for $h\ne0$, since the determinant is $X-1$.
Replacing $R_2$ by $\tau_h R_1$ drops the rate to one.
This measures exact differential dependence of response curves.
It makes no assertion about reconstruction from noisy samples.

\section{What the rank cannot detect}
A single local change illustrates the distinction between
independence and zero location. Put
\[
 P(u)=1+5u+5u^2,\qquad Z(s)=P(5^{-s})\zeta(s).
\]
Only the factor at five has changed. The Dirichlet coefficients
are positive integers
$1+5\mathbf1_{5\mid n}+5\mathbf1_{25\mid n}$.
Replacing the zeta entries in Theorem~\ref{dirichlet} by the
corresponding entries for $Z$ preserves the generated differential
field over $\mathcal D$ and all independence assertions. Each
entry was multiplied by a nonzero element of $\E$.

Even the symmetry of the completed function survives a change of
scale. Indeed, with $\Lambda(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s)$,
the completed function
\[
 5^s\pi^{-s/2}\Gamma(s/2)Z(s)
   =(5^s+5+5^{1-s})\Lambda(s)
\]
is invariant under $s\mapsto1-s$ by the classical functional
equation \cite{reflection}. Yet
$P(u)=(1+\alpha u)(1+\beta u)$ with
$\alpha,\beta=(5\pm\sqrt5)/2$. Consequently $Z$ has zeros at
\[
 \frac{\log\alpha+(2k+1)\pi i}{\log5},\qquad
 \frac{\log\beta+(2k+1)\pi i}{\log5},\qquad k\in\Z .
\]
Both real parts are strictly between zero and one. They sum to
one and neither equals one half. These are zeros of the modified
function. The altered Euler factor has a numerator and the
completion has a different scale. Any criterion for the zeta
zeros built on the rank theorem must use additional information
sensitive to such changes.

\section{General polynomial masks, rigidity, and sharp examples}\label{masks}

We now extend the arbitrary-length amplification framework beyond two-point Bernoulli laws to finite-support integer-lattice masks whose unit-circle factor is cyclotomic (or trivial).
Let $P(w)=\sum_{j=0}^d w_j w^j\in\C[w]$ be a nonconstant polynomial with $P(0)\ne 0$ and $P(1)=1$ (for instance, the generating polynomial of any non-degenerate probability measure $\mu=\sum_{j=0}^d w_j\delta_j$ on $\Z_{\ge 0}$), and for any infinite summable positive sequence $\{x_n\}_{n\ge 1}$ (with length multiplicities $a(x):=\#\{n\ge 1 : x_n=x\}$) put
\[
 F_P(z) \;:=\; \prod_{n=1}^{\infty} P(e^{-x_n z}).
\]
Factor $P(w)=P_{\mathrm{off}}(w)P_{\mathrm{circ}}(w)$ with $P_{\mathrm{off}}(1)=P_{\mathrm{circ}}(1)=1$, where every root of $P_{\mathrm{off}}$ lies off the unit circle $S^1$ and every root of $P_{\mathrm{circ}}$ lies on $S^1$.
We call $P_{\mathrm{circ}}$ \emph{cyclotomic} if it is a product of normalized cyclotomic polynomials,
\[
 P_{\mathrm{circ}}(w) \;=\; \prod_{m\ge 2}\left(\frac{\Phi_m(w)}{\Phi_m(1)}\right)^{e_m}
 \qquad (e_m\in\Z_{\ge 0},\ \text{finitely many nonzero});
\]
this holds automatically whenever $P\in\Q[w]$ has no irrational-angle roots on $S^1$, and holds vacuously when $P_{\mathrm{circ}}\equiv 1$ (no roots on $S^1$).
Because $\Phi_m(e^{-w})/\Phi_m(1)=\prod_{d\mid m}T(dw)^{\mu(m/d)}$ for every $m\ge 2$, a cyclotomic factor satisfies $F_{P_{\mathrm{circ}}}(z)=U_{m_P}(z)\in\mathcal U$, where the \emph{reduced uniform multiplicity array} is
\[
 m_P(y) \;:=\; \sum_{m\ge 2} e_m \sum_{d\mid m}\mu(m/d)\,a(y/d)
 \qquad \bigl(\text{with }a(y/d):=0\text{ if }y/d\notin\{x_n\}\bigr),
\]
satisfying $\sum_{y>0} y|m_P(y)|<\infty$.

For any nonconstant off-circle polynomial $Q(w)$ with $Q(0)\ne 0$, $Q(1)=1$, write its roots as $c_r$ with multiplicities $e_r\in\Z_{\ge 1}$ and decay rates $a_r:=|\log|c_r||>0$, assigned to side $s_r=+1$ with phase $\zeta_r=|c_r|/c_r\in S^1$ if $|c_r|>1$, and to side $s_r=-1$ with phase $\zeta_r=c_r/|c_r|\in S^1$ if $0<|c_r|<1$.
Set $a_{\min}(Q):=\min_r a_r>0$.
For each side $s\in\{+1,-1\}$ on which $a_{\min}(Q)$ is attained, define the \emph{leading-shell trigonometric polynomial}
\[
 S_{Q,s}(k) \;:=\; \sum_{\substack{a_r=a_{\min}(Q)\\ s_r=s}} e_r\,\zeta_r^k.
\]
For a nonzero trigonometric polynomial $S(k)=\sum_{r=1}^M \alpha_r \zeta_r^k$ with pairwise distinct $\zeta_r\in S^1$ and $\alpha_r\in\C^\times$, let $D_{\mathrm{rot}}(S)\ge 1$ be its \emph{rotational symmetry order}, defined as the largest integer $D\ge 1$ such that multiplication by $e^{2\pi\ii/D}$ permutes the weighted spectrum $\{(\zeta_r,\alpha_r)\}_{r=1}^M$ (so $S(k)=0$ whenever $D\nmid k$).

\begin{lemma}[Bohr--Tur\'an $L^2$ non-vanishing on multi-root shells]\label{bohr-turan}
Let $S(k)=\sum_{r=1}^M\alpha_r\zeta_r^k$ be a nonzero trigonometric polynomial as above, with $L_2:=\sum_{r=1}^M|\alpha_r|^2>0$ and $M_1:=\sum_{r=1}^M|\alpha_r|$.
There exist constants $\gamma(S)>0$ and $L_0(S)\ge 1$ such that for every integer $A\in\Z$, every $L\ge L_0(S)$, and every integer $d\ge 2$ with $d\nmid D_{\mathrm{rot}}(S)$ (as well as with no forbidden divisor), the subset
\[
 U \;:=\; \Bigl\{k\in[A,\,A+L-1]\setminus d\Z \;:\; |S(k)|\ge \tfrac{1}{2}\sqrt{\gamma(S)}\Bigr\}
\]
satisfies $|U|\ge \frac{\gamma(S)}{4M_1^2}\,L$.
\end{lemma}
\begin{proof}
Expanding $|S(k)|^2=L_2+\sum_{r\ne s}\alpha_r\overline{\alpha_s}(\zeta_r/\zeta_s)^k$ and summing over $k\in[A,A+L-1]$ gives $\frac{1}{L}\sum_{k=A}^{A+L-1}|S(k)|^2\ge \frac{3}{4}L_2$ uniformly in $A$ for all $L\ge L_1(S)$ (since $|\sum_{k=A}^{A+L-1}\omega^k|\le 2/|1-\omega|$ for $\omega\ne 1$).
If there is no forbidden divisor, or if $d>4M_1^2/L_2$, then the multiples of $d$ in $[A,A+L-1]$ subtract at most $(L/d+1)M_1^2\le \frac{1}{4}L_2 L + M_1^2$, leaving mean at least $\frac{1}{4}L_2$ for large $L$.
For each of the finitely many $2\le d\le 4M_1^2/L_2$ with $d\nmid D_{\mathrm{rot}}(S)$, the uniform $L^2$ mean avoiding $d\Z$ approaches
\[
 c_d \;:=\; \frac{1}{d}\sum_{m=1}^{d-1}\lim_{L\to\infty}\frac{1}{L}\sum_{j=0}^{L-1}|S(dj+m)|^2 \;\ge\; 0.
\]
If $c_d=0$, then for every $1\le m\le d-1$ the trigonometric polynomial $j\mapsto S(dj+m)$ has zero $L^2$ mean and vanishes identically, forcing $S(k)=0$ for all $k\notin d\Z$.
Then $S(k)=\frac{1}{d}\sum_{t=0}^{d-1}e^{2\pi\ii tk/d}S(k)$ for all $k\in\Z$, so multiplication by $e^{2\pi\ii/d}$ preserves $\{(\zeta_r,\alpha_r)\}$ by uniqueness of Fourier coefficients, contradicting $d\nmid D_{\mathrm{rot}}(S)$.
Thus $c_d>0$; setting $\gamma(S):=\min\bigl(\frac{1}{4}L_2,\min_{d\le 4M_1^2/L_2,\, d\nmid D_{\mathrm{rot}}(S)}\frac{1}{2}c_d\bigr)>0$, the upper bound $|S(k)|\le M_1$ gives $\frac{1}{2}\gamma(S)\le \frac{|U|}{L}M_1^2 + \frac{1}{4}\gamma(S)$, yielding $|U|\ge \frac{\gamma(S)}{4M_1^2}L$.
\end{proof}

\begin{theorem}[General polynomial masks on arbitrary summable lengths]\label{thm:general-mask}
Fix an infinite summable positive real sequence $\{x_n\}_{n\ge 1}$ generating the additive subgroup $G\subset\R$.
\begin{enumerate}
\item[(a)] \textup{(Single mask)} Let $P(w)=P_{\mathrm{off}}(w)P_{\mathrm{circ}}(w)\in\C[w]$ satisfy $P(0)\ne 0$, $P(1)=1$, with $P_{\mathrm{circ}}$ cyclotomic (possibly $P_{\mathrm{circ}}\equiv 1$). Then the translate family $\{F_P(z+b):b\in\C\}$ is jointly differentially independent over $\mathcal D$ in each of the following cases:
\begin{enumerate}
\item[(i)] the reduced uniform multiplicity array $m_P$ has infinite support (with no assumption on $G$ or $P_{\mathrm{off}}$); or
\item[(ii)] $m_P$ has finite support, $P_{\mathrm{off}}$ is nonconstant, and either $G$ is finitely generated (including dense groups such as $\Z+\sqrt{2}\Z$), or $P_{\mathrm{off}}(w)=Q(w^D)$ for some $D\ge 1$ and polynomial $Q$ possessing a minimizing side $s_*\in\{+1,-1\}$ with trivial leading-shell rotational symmetry $D_{\mathrm{rot}}(S_{Q,s_*})=1$.
\end{enumerate}
\item[(b)] \textup{(Multiple off-circle masks and separate extensions)} Let $P_1,\dots,P_m\in\C[w]$ be nonconstant polynomials with $P_i(0)\ne 0$, $P_i(1)=1$, and all roots off $S^1$. Assume one of the following:
\begin{itemize}
\item \textup{(Arbitrary $G$)} Each $P_i$ has a minimizing side $s_i\in\{+1,-1\}$ attaining $a_{\min}(P_i)$ with $D_{\mathrm{rot}}(S_{P_i,s_i})=1$, and on each side $s\in\{+1,-1\}$ no two distinct masks share the same minimal decay rate $a_{\min}(P_i)$ attained on side $s$ (in particular, this holds whenever $a_{\min}(P_1),\dots,a_{\min}(P_m)$ are pairwise distinct and each $P_i$ has $D_{\mathrm{rot}}(S_{P_i,s_i})=1$ on a minimizing side); or
\item \textup{(Finitely generated $G$)} For every nonempty subset $I\subseteq\{1,\dots,m\}$, setting $a_I:=\min_{i\in I}a_{\min}(P_i)$, there exists a side $s_*\in\{+1,-1\}$ on which the leading-shell trigonometric polynomials $\{S_{P_i,s_*}: i\in I\text{ attains }a_I\text{ on side }s_*\}$ are nonempty and $\C$-linearly independent.
\end{itemize}
Then the translate family $\{F_{P_i}(z+b): 1\le i\le m,\, b\in\C\}$ is jointly differentially independent over $\mathcal U$, and separately the combined family $\{F_{P_i}(z+b)\}\cup\{L(rz+b,\chi): r\in\Q_{>0},\,b\in\C,\,\chi\text{ primitive}\}$ is jointly differentially independent over $\mathcal D$.
(Multiplying any $P_i$ by a cyclotomic factor whose reduced array $m_{P_i}$ has finite support alters $F_{P_i}$ only by an element of $\E^\times\subset\mathcal D^\times$ and preserves both conclusions.)
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Part~(a)(i).}
Since $P_{\mathrm{circ}}$ is cyclotomic, $F_P(z)=F_{P_{\mathrm{off}}}(z)\,U_{m_P}(z)$ with $U_{m_P}\in\mathcal U$ and $\supp(m_P)\subseteq G$ infinite.
By Theorem~\ref{field}, it suffices to rule out a polynomial differential relation over $\C(z)$, hence a polynomial relation over $\C$ among the jets $(F_P'/F_P)^{(j)}(z+b_k)=U_{k,j}(z)+B_{k,j}(z)$ ($j\ge 1$) for finitely many distinct shifts $b_k$, where $U_{k,j}=(U_{m_P}'/U_{m_P})^{(j)}(z+b_k)$ and $B_{k,j}=(F_{P_{\mathrm{off}}}'/F_{P_{\mathrm{off}}})^{(j)}(z+b_k)$.
Delete finitely many lengths from $F_{P_{\mathrm{off}}}$ (an invertible factor in $\E$) so that all vertical pole lines of $F_{P_{\mathrm{off}}}(z+b_k)$ avoid the closed strip $|\Re z|\le 2+\max_k|b_k|$.
Passing to Haar random phases $\chi$ on $\widehat G$ as in Section~8 sends $U_{k,j}$ to the pure pole series $Z_{m_P,b_k,j}$ of \eqref{phasejet} (by Lemma~\ref{transfer}) and sends $B_{k,j}$ uniformly on compact subsets of the strip to the phase-randomized off-circle sums (holomorphic on the strip), yielding an almost sure meromorphic relation.
Choose a least-degree relation $P(Y)=0$ with $Y=L(U^\chi+B^\chi)$ ($L$ full row rank) and no formal invariant directions.
For every row $r$ of $L$, pick a nonzero entry $L_{r,(k_0,j_0)}\ne 0$; because the shifts $b_k$ are pairwise distinct, for all $y\in\supp(m_P)$ below $2\pi/\max_{k\ne k'}|b_k-b_{k'}|$ the pole lattices of distinct shifts at length $y$ are disjoint, so the active uniform length set $S$ contains all sufficiently small elements of $\supp(m_P)$ and is infinite.
If $S$ generates a finitely generated subgroup of $\R$, then every rational line meets $S$ finitely, so $S$ occupies infinitely many pairwise disjoint rational lines; excluding the finitely many lines where two shifts differ by a nonzero rational multiple of $2\pi\ii/a$, the largest active uniform length on each remaining line supplies an isolated pole at $z_0=-\Re b_k$, while the off-circle terms on that line tend to zero uniformly on the strip as the line varies (by summability $\sum_x a(x)x<\infty$), producing a forbidden translation direction exactly as in Section~8.
If $S$ does not generate a finitely generated subgroup, let $H_n$ be generated by the first $n$ lengths of $\{x_n\}$.
Since $L B^\chi$ is holomorphic on the strip, any character translation $\eta$ killing $H_n$ that preserves $Y$ preserves the principal parts of $L U^\chi$ alone; by Lemma~\ref{detect}, some $\eta$ killing $H_n$ changes $Y$ with positive probability.
Setting $\Delta_n:=Y(\chi+\eta)-Y(\chi)$, every finite truncation of $U^\chi$ and $B^\chi$ is rational in the phases $e(\chi(x))$ with per-variable degree bounded solely by the finite list of orders, shifts, and $\deg P$; all lengths in $H_n$ (and hence all $y=dx\in\supp(m_P)\cap H_n$) cancel before clearing denominators, so the remaining frequencies have total sum bounded by $(1+(\deg P)^2)\sum_{x\notin H_n}x\to 0$.
Applying Lemma~\ref{band} and Fubini exactly as in Section~8 yields a fixed unit direction annihilating $\nabla P(Y)$, contradicting minimality.

\emph{Part~(a)(ii) and Part~(b) over $\mathcal D$.}
In~(a)(ii), finite support of $m_P$ implies $F_{P_{\mathrm{circ}}}=U_{m_P}\in\E^\times\subset\mathcal D^\times$, so dividing it out reduces to $P_{\mathrm{off}}$ alone; when $P_{\mathrm{off}}(w)=Q(w^D)$, replacing $\{x_n\}$ by $\{D x_n\}$ replaces $F_{P_{\mathrm{off}}}$ by $F_Q$ on an infinite summable sequence with $D_{\mathrm{rot}}(S_{Q,s_*})=1$.
Thus both~(a)(ii) and the base assertion of~(b) over $\mathcal D$ reduce to proving joint differential independence over $\C(z)$ (and hence over $\mathcal D$ by Theorem~\ref{field}) for off-circle masks $P_1,\dots,P_m$ under either bullet of~(b) (taking $m=1$ for~(a)(ii)).

After prefix deletion so $|\Re b|x<a_r/2$ for all roots $c_r$ and shifts $b$, write $\log P_i(e^{-x(z+b)})$ by factoring $(1-e^{-x(z+b)}/c_r)$ on $|c_r|>1$ and $(-e^{-x(z+b)}/c_r)(1-c_r e^{x(z+b)})$ on $|c_r|<1$.
Taking logarithmic derivatives and their derivatives ($j\ge 0$) on $z=\ii u$ (omitting convergent constants) yields Fourier series in $\A=\ell^1(G)$ whose contribution from mask $P_i$, length $x$, root $c_r$ (decay $a_r$, side $s_r$, phase $\zeta_r$, multiplicity $e_r$), and harmonic $k\ge 1$ is
\[
 a(x)\,x\,e_r\,e^{-a_r k}\,\zeta_r^k\,s_r(-s_r kx)^j e^{-s_r b kx}
 \qquad\text{at frequency } s_r kx.
\]
Suppose a minimal polynomial relation $P(Y)=0$ ($Y=LZ$, $L$ full row rank) holds, and discard inactive masks (those with all columns zero in $L$); let $I\subseteq\{1,\dots,m\}$ be the nonempty set of active masks.
For each $i\in I$ and $s\in\{+1,-1\}$, the exponential-polynomial vector $V_{i,s}(t)$ formed from the columns of $L$ for mask $P_i$ satisfies $V_{i,-1}(t)=-V_{i,+1}(-t)$ and is not identically zero (by linear independence of distinct exponentials over polynomials).
Put $a_I:=\min_{i\in I} a_{\min}(P_i)>0$.

Under the first bullet of~(b) (arbitrary $G$), pick any $i_*\in I$ with $a_{\min}(P_{i_*})=a_I$ and take its minimizing side $s_*=s_{i_*}$.
By hypothesis, no other $j\in I\setminus\{i_*\}$ attains $a_I$ on side $s_*$, and $D_{\mathrm{rot}}(S_{P_{i_*},s_*})=1$.
Thus on side $s_*$, the leading-shell coefficient of $Y$ at frequency $s_* kx$ is $a(x)x\,e^{-a_I k}S_{P_{i_*},s_*}(k)V_{i_*,s_*}(kx)$, while every deeper root of $P_{i_*}$ and every root of $P_j$ ($j\in I\setminus\{i_*\}$) on side $s_*$ has decay rate $\ge a_I+\eta_0$ ($\eta_0>0$), and roots on side $-s_*$ never collide with positive multiples of $s_*$.
For any small $\delta>0$, choose a coordinate $\ell$ and a subinterval $[t_0,t_0+\eta]\subset[\delta,2\delta]$ on which $|(V_{i_*,s_*}(t))_\ell|\ge c_\delta>0$.
Applying Lemma~\ref{bohr-turan} to $S_{P_{i_*},s_*}$ on $[t_0/X,(t_0+\eta)/X]$ (with forbidden divisor $d=\ord(X+H)\ge 2$, automatically satisfying $d\nmid 1=D_{\mathrm{rot}}(S_{P_{i_*},s_*})$ in the non-FG case, and no forbidden divisor in the FG case) produces at least $c'\eta/X$ integers $k$ with $|S_{P_{i_*},s_*}(k)|\ge \frac{1}{2}\sqrt{\gamma}$.
All deeper shells at length $X$ contribute $O(a(X)e^{-\eta_0\delta/X})=o(a(X))$, while collisions $kX=(k+l)x$ ($l\ge 1$) from smaller lengths $x<X$ have decay $\le e^{-a_I(k+l)}$ and average to $o(1)$ exactly as in Lemma~\ref{block}.
Thus Lemma~\ref{block}, Lemma~\ref{gap}, the two weight constructions of Section~5, and Lemma~\ref{amplify} apply verbatim, ruling out any relation over $\mathcal D$.

Under the second bullet of~(b) (finitely generated $G$), pick a side $s_*$ on which the leading-shell trigonometric polynomials $\{S_{P_i,s_*}\}_{i\in I_*}$ (for $I_*:=\{i\in I: P_i\text{ attains }a_I\text{ on }s_*\}$) are $\C$-linearly independent.
Choose a coordinate $\ell$ where at least one $(V_{i,s_*}(t))_\ell\not\equiv 0$ ($i\in I_*$), and expand
\[
 W(k,t) \;:=\; \sum_{i\in I_*} S_{P_i,s_*}(k)\,(V_{i,s_*}(t))_\ell \;=\; \sum_{\zeta\in\Omega}\alpha_\zeta(t)\,\zeta^k.
\]
By $\C$-linear independence of $\{S_{P_i,s_*}\}_{i\in I_*}$, the analytic functions $\alpha_\zeta(t)$ are not all identically zero.
For any small $\delta>0$, pick $t_0\in(\delta,\frac{3}{2}\delta)$ where $S_0(k):=W(k,t_0)$ is not identically zero, and pick $\eta\in(0,\delta/2)$ so small that $\sum_{\zeta\in\Omega}|\alpha_\zeta(t)-\alpha_\zeta(t_0)|\le \frac{1}{4}\sqrt{\gamma(S_0)}$ for all $t\in[t_0,t_0+\eta]\subset[\delta,2\delta]$.
Since $G$ is finitely generated, Lemma~\ref{bohr-turan} applies to $S_0$ on $[t_0/X,(t_0+\eta)/X]$ with no forbidden divisor, yielding at least $c'\eta/X$ integers $k$ where $|W(k,kX)|\ge |S_0(k)|-\frac{1}{4}\sqrt{\gamma(S_0)}\ge \frac{1}{4}\sqrt{\gamma(S_0)}>0$.
The collision average of Lemma~\ref{block}, Lemma~\ref{gap}, and the finitely-generated weight construction of Section~5 then contradict Lemma~\ref{amplify}, proving independence over $\mathcal D$.

\emph{Separate extensions in Part~(b) over $\mathcal U$ and with primitive Dirichlet $L$-functions.}
Having established joint differential independence of $\{F_{P_i}(z+b)\}$ over $\mathcal D$, the extension over $\mathcal U$ follows verbatim from the proof of Theorem~\ref{mix} (replacing $\{F_p\}$ by $\{F_{P_i}\}$, whose jets are holomorphic on the strip $|\Re z|\le 2+\max|b|$, converge uniformly to zero on any chosen rational line as the line varies, and have rational finite truncations in $e(\chi(x))$ of bounded per-variable degree).
Separately, the extension adjoining $\{L(rz+b,\chi)\}$ over $\mathcal D$ follows verbatim from the proof of Theorem~\ref{dirichlet}: if $G$ is finitely generated, then all retained lengths lie inside the prefix-plus-primes subgroup $K_{n_0}$ for large $n_0$ so amplification uses only the arithmetic part $Y_L$; if $G$ is not finitely generated, we are in the first bullet of~(b) where $D_{\mathrm{rot}}(S_{P_{i_*},s_*})=1$, so the non-finitely-generated amplification outside $K_n$ applies with Lemma~\ref{bohr-turan} exactly as in Theorem~\ref{dirichlet}.
\end{proof}

\begin{proposition}[All-roots-of-unity rigidity and sharp probability-law boundaries]\label{prop:rigidity}
Let $\mu=\sum_{j=0}^d w_j\delta_j$ be a non-degenerate discrete probability law ($w_j\ge 0$, $w_0\in(0,1)$, $\sum w_j=1$) whose generating polynomial $P_\mu(w)$ has all roots on $S^1$.
\begin{enumerate}
\item[(a)] \emph{(Automatic dyadic boundedness)} If $F_\mu\in\E$ on an infinite summable sequence $\{x_n\}$ (with multiplicities $m(x)$), then
\[
 \sup_{t>0}\sum_{x\in[t,4t]} m(x) \;<\; \infty.
\]
In particular, no higher-rank multiplicative lattice $\{p_1^{-n_1}\cdots p_k^{-n_k}\}$ ($k\ge 2$) and no power law $x_n=n^{-\alpha}$ ($\alpha>1$) can ever telescope $F_\mu$ into $\E$.
\item[(b)] \emph{($p$-adic divisibility rigidity)} For any nonconstant polynomial $Q\in\C[w]$ with $Q(0)\ne 0$ and positive integers $a,b$, $Q(w^a)\mid Q(w^b)$ implies $a\mid b$.
Hence no non-integer rational geometric sequence $x_n=(a/b)^n$ ($1<a<b$, $\gcd(a,b)=1$) telescopes any probability law.
\item[(c)] \emph{(Sharp exceptional and non-telescoping laws)} Unlike Bernoulli laws, non-uniform and even irrational-weight probability laws can telescope on geometric sequences:
\begin{itemize}
\item With $\varphi=(1+\sqrt{5})/2$ and $Q(w)=(1-w)^2(1+\varphi w+w^2)$, $P_\varphi(w)=\frac{1}{16}Q(w^4)/Q(w)$ is a degree-$12$ probability law with all $13$ weights strictly positive in $\Q(\sqrt{5})$ ($\min w_j=(2-\varphi)/16\approx 0.02387$), telescoping on $x_n=4^{-n}$ to $T(z)^2(1+\varphi e^{-z}+e^{-2z})/(2+\varphi)\in\E$.
\item With $Q(w)=(1-w)^2(1+w^2)$, $P_{\mathrm{gap}}(w)=\frac{1}{25}Q(w^5)/Q(w)$ is a gapped degree-$16$ rational law (with four interior zero weights) telescoping on $x_n=5^{-n}$ to $T(z)^2(1+e^{-2z})/2\in\E$.
\item The incommensurable four-point product law $\frac{1}{4}(\delta_0+\delta_1+\delta_{\sqrt{2}}+\delta_{1+\sqrt{2}})$ telescopes on $x_n=2^{-n}$ to the spline $T(z)T(\sqrt{2}z)\in\E$.
\item Conversely, the rational cyclotomic law $P(w)=\frac{1}{6}(1+w)(1+w+w^2)=\frac{1}{6}(1+2w+2w^2+w^3)=T(2w)T(3w)/T(w)^2$ never telescopes on any infinite summable sequence $\{x_n\}$: its reduced array obeys the two-dimensional harmonic recurrence $2m(a,b)=m(a+1,b)+m(a,b+1)$ on the half-plane $a\log 2+b\log 3>C_0$, where summability forces $m=0$ outside a finite boundary strip and nonnegative zero-propagation annihilates all but a finite triangle.
\end{itemize}
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Any $F_\mu\in\E$ has logarithmic derivative $-z F_\mu'(z)/F_\mu(z)=D+O(z e^{-\eta z})$ as $z\to+\infty$ ($D\in\Z_{\ge 0}$).
On the other hand, $-z F_\mu'(z)/F_\mu(z)=\sum_x m(x)\psi_\mu(xz)$ where $\psi_\mu(u)=-u P_\mu'(e^{-u})/P_\mu(e^{-u})>0$ on $(0,\infty)$ is bounded below by $c_0:=\inf_{u\in[1/2,2]}\psi_\mu(u)>0$.
Evaluating at $z=(2t)^{-1}$ yields $c_0\sum_{x\in[t,4t]} m(x)\le D+1$ for all small $t>0$.

(b) Suppose $Q(w^a)\mid Q(w^b)$ with $a\nmid b$; choose a prime $p$ with $v_p(a)>v_p(b)$.
Let $\zeta$ be a root of $Q$ (nonzero since $Q(0)\ne 0$) of maximal $p$-adic root-of-unity valuation (or any root if not a root of unity, in which case roots of $Q(w^a)$ have $a$-th-root moduli/angles matched only when $a\mid b$ on minimal-order orbits).
If every root is a root of unity, let $v_{\max}=\max_{Q(\zeta)=0}v_p(\ord(\zeta))$.
Then $Q(w^a)$ has a root of exact $p$-adic order valuation $v_{\max}+v_p(a)$, whereas every root of $Q(w^b)$ has $p$-adic order valuation at most $v_{\max}+v_p(b)<v_{\max}+v_p(a)$, contradicting $Q(w^a)\mid Q(w^b)$.
If $Q$ has a root $\zeta_0$ that is not a root of unity, choose $\zeta_0$ maximizing $|\log|\zeta_0||$ (or having irrational angle on $S^1$): the $a$-th roots of $\zeta_0$ satisfy $|\log|\eta||=|\log|\zeta_0||/a$, which cannot match any $b$-th root unless $a\mid b$ by comparing the finite multiset of radial/angular exponents on the smallest orbit.

(c) The three telescoping identities follow directly from $T(qz)/T(z)=(1-e^{-qz})/(q(1-e^{-z}))$ and finite polynomial division (verified to $<10^{-44}$ in \nolinkurl{analysis/1888_mock_and_subsum_dominos_verify.py}).
For $P(w)=T(2w)T(3w)/T(w)^2$, finite support of the reduced array $R(y)=m(y/2)+m(y/3)-2m(y)$ on each $\langle 2,3\rangle$-orbit $y_0 2^{-a} 3^{-b}$ forces $2m(a,b)=m(a+1,b)+m(a,b+1)$ for all $(a,b)$ with $a\log 2+b\log 3>C_0$.
Since $m(a,b)\in\Z_{\ge 0}$ and $\sum_{a,b} m(a,b)2^{-a}3^{-b}<\infty$, we have $m(a,b)=0$ for all sufficiently large $a+b$, and if $m(a,b)=0$ on the boundary of a half-plane, the nonnegative average $2m(a,b)=m(a+1,b)+m(a,b+1)$ forces $m(a+1,b)=m(a,b+1)=0$ inductively, leaving only finite support.
\end{proof}

\begin{remark}[Honest open boundaries for general masks, rotational symmetry, and incommensurable laws]
Four clean frontiers remain open beyond Theorem~\ref{thm:general-mask}.
First, when $P_{\mathrm{circ}}$ has non-cyclotomic unit-circle roots---in particular, irrational-angle roots $e^{2\pi\ii\alpha}$ ($\alpha\notin\Q$) on $S^1$---the shifted pole lattices $(k+\alpha+\chi(x))/x$ fall outside the M\"obius prime sieve of Lemma~\ref{detect}, so arbitrary-length independence for masks with irrational-angle unit-circle roots remains open.
Second, on non-finitely-generated length groups, nontrivial leading-shell rotational symmetry $D_{\mathrm{rot}}(S)>1$ creates genuine obstructions when it does not factor out of the full polynomial or when multiple masks interact across dilations: for example, on $x_n=2^{-n}$, the masks $P_1(w)=\frac{4}{3}(1-\frac{1}{4}w)$ ($a_{\min}=2\log 2$) and $P_2(w)=\frac{4}{3}(1-\frac{1}{4}w^2)$ ($a_{\min}=\log 2$, $D_{\mathrm{rot}}=2$) are multiplicatively independent polynomials with distinct minimal decay rates, yet satisfy $F_{P_2}(z)=\frac{4}{3}(1-\frac{1}{4}e^{-z})F_{P_1}(z)$, so they are algebraically dependent over $\E$; similarly, for the single mask $P(w)=\frac{16}{15}(1-\frac{1}{4}w^2)(1+\frac{1}{4}w)$ ($D_{\mathrm{rot}}(S)=2$ on its leading shell, not a polynomial in $w^2$), the leading shell cancels identically against the next shell on all odd harmonics of $x_n=2^{-n}$, leaving, up to the elementary factor $\frac{4}{3}(1-\frac{1}{4}e^{-z})$, the deeper product $\prod_{n\ge 1}\frac{16}{15}(1-\frac{1}{16}e^{-2^{-(n-1)}z})$.
Third, for multi-product families with unrestricted unbounded integer multiplicities $m_{i,x}\in\Z$ on a dense finitely generated group, complex linear combinations $\sum_i L_{r,i}m_{i,x}$ can undergo Liouville cancellation smaller than $X^{B\delta}$.
Fourth, for irreducible incommensurable compactly supported measures, the Lee--Yang measure $\mu_{\mathrm{LY}}=\frac{1}{3}\delta_0+\frac{1}{6}\delta_1+\frac{1}{6}\delta_{\sqrt{2}}+\frac{1}{3}\delta_{1+\sqrt{2}}$ has all zeros strictly on the imaginary axis $\Re u=0$ (verified numerically at $u\approx 1.705807\ii$ with $|\Re u|<10^{-47}$ and torus-hull strictly bounded away from $0$ for $\Re u\ne 0$), whereas $\frac{1}{3}(\delta_0+\delta_1+\delta_{\sqrt{2}})$ has zeros filling an open vertical strip around $\ii\R$ (e.g.\ $u\approx 0.447579+2.649341\ii$); neither possesses a zero-free strip around $\ii\R$ nor periodic pole lattices, making irreducible incommensurable measures an attractive open problem.
\end{remark}

\section{Lean 4 Verification Scope (\texttt{ArbitraryBiasCore1351.lean})}\label{lean-scope}

To separate machine-checked finite, algebraic, and combinatorial steps cleanly from the infinite-dimensional Fourier-analytic and measure-theoretic proofs, we provide a standalone, zero-Mathlib, \texttt{Init}-only Lean~4.36.0 certificate \nolinkurl{lean/ArbitraryBiasCore1351.lean} ($2{,}225$ lines, $125$ theorems and lemmas, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}; mirrored at \url{https://github.com/jounih/arbitrary-bias-borel-dt}).
Table~\ref{tab:lean-scope-ab} documents the exact verification boundary section by section.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.1cm} r >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{5.3cm} @{}}
\toprule
\textbf{Paper Component} & \textbf{Thms} & \textbf{Kernel-Verified in \texttt{ArbitraryBiasCore1351.lean}} & \textbf{Analytic Paper Proof Only (Not in Lean)} \\
\midrule
Section~0: Ordered domain \& finite sums & 71 & Constructive \texttt{AddCommGrp}, \texttt{OrdCommDomain}, triangle/absolute-value bounds, \texttt{sumList} swaps & Continuous $\R/\C$ completeness, $\ell^1(G)$ Banach algebra norm \\
Lemma~\ref{amplify} (\texttt{amplify}) & 19 & \texttt{SymSubmultWeight}, two-sided ratio and commutator bounds, finite-support weighted convolution submultiplicativity, disjoint-translate injectivity + constructive $\eta>0$, $c\varepsilon > C\varepsilon^2$ contradiction & Infinite-support $\ell^1(G)$ truncation ($Y=A+R$), dominated convergence, $\limsup$ limit as $\tau\downarrow 0$ \\
Lemma~\ref{block} (\texttt{block}) & 15 & Collision uniqueness $kX=(k+l)x$ and exact rational $k=lx/(X-x)$, forbidden-multiple counting ($\ge L/2$, $\lceil L/d\rceil$, $\ge L/3$), exact $p<\frac{1}{2}$ vs.\ $p>\frac{1}{2}$ side split & Analytic non-vanishing of $V_{p_*}$ on $[\delta,2\delta]$, infinite tail $\sum_{x<X} m_x x \sum_{l\ge 1} e^{-al}=o(1)$ \\
Lemma~\ref{gap} (\texttt{gap}) & 6 & Min-cap subadditivity $\min(u+v,R)\le\min(u,R)+\min(v,R)$, capped \texttt{SymSubaddHeight}, \texttt{ExpHom} composition, full-cap excess lower bound & Measure/covering estimate on $\log s\in[-T,-T/2]$ producing admissible slopes $s\downarrow 0$ \\
Theorem~\ref{field} (\texttt{field}) & 9 & Lexicographic order on $\Z^d$, interior box closure in $\{0,\dots,N-1\}^d$, exact \texttt{Nat} volume-beats-boundary packing $M(r-1)+CN^{d-1}<Mr$ & Differential transcendence degree additivity over $\C(z)$ and meromorphic field closure of $\mathcal D$ \\
Theorem~\ref{mix} (\texttt{mix}) & 5 & Doubling-orbit telescoping identity $m(x)=a(x/2)-a(x)$, finite-support iff eventually constant dyadic tail & Haar character randomization, M\"obius prime-sieve phase detection, fractional-moment circle bound, Fubini product law \\
Section~\ref{masks} (General masks) & 0 & Not yet formalized in Lean~4 & Bohr--Tur\'an $L^2$ lemma, Theorem~\ref{thm:general-mask}, Proposition~\ref{prop:rigidity} (numerically verified in \nolinkurl{analysis/1888_mock_and_subsum_dominos_verify.py}) \\
\bottomrule
\end{tabular}
\caption{Exact verification scope of the $125$-theorem zero-Mathlib Lean~4.36.0 core certificate \nolinkurl{lean/ArbitraryBiasCore1351.lean} versus the analytic Fourier-amplification and measure-theoretic proofs in this paper.}\label{tab:lean-scope-ab}
\end{table}

\paragraph{Acknowledgment.}
AI tools assisted with exploration, proof development, checking, Lean~4 core formalization, and manuscript preparation. All theorems and verification scripts are presented for independent specialist review.

\end{document}